\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=150mm,textheight=228mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{tikz-cd}
\usetikzlibrary{calc,fit,arrows.meta}
\tikzset{cgtip/.tip={Triangle[length=2.2pt,width=3pt]},>=cgtip}
\tikzcdset{arrow style=tikz,diagrams={>=cgtip}}
\usepackage{booktabs,array,tabularx,longtable}
\usepackage{enumitem}
\setlist{itemsep=1pt,topsep=2pt,parsep=0pt}
\setlist[enumerate]{font=\upshape}
\makeatletter\@beginparpenalty=\@M\makeatother
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{1.3\linespacing\@plus.5\linespacing}{.8\linespacing}{\normalfont\Large\bfseries\def\@secnumfont{\bfseries}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{.7\linespacing\@plus.3\linespacing}{.3\linespacing}{\normalfont\large\bfseries\def\@secnumfont{\bfseries}}}
\def\l@section{\@tocline{1}{0pt}{0pt}{}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{1.5pc}{5pc}{}}
\makeatother
\usepackage[expansion=false]{microtype}
\usepackage[section]{placeins}
\usepackage{flafter}
\usepackage[colorlinks=true,linkcolor={blue!50!black},citecolor={green!40!black},urlcolor={blue!50!black}]{hyperref}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\cat}[1]{\mathscr{#1}}

\newcommand{\Cat}{\mathbf{Cat}}
\newcommand{\sCat}{\mathsf{Cat}}

\newcommand{\Set}{\mathsf{Set}}

\newcommand{\lto}{\mathrel{\ooalign{\hfil$\mapstochar\mkern4mu$\hfil\cr$\to$\cr}}}

\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\sq}{\mathbin{;}}
\newcommand{\semiglyph}[1]{\tikz[baseline=-0.3ex,line join=round,x=1ex,y=1ex]{%
  \path[#1] (0,0.78) circle (0.3);
  \path[#1] (0.32,0.0) arc (0:180:0.32) .. controls (-0.32,-0.24) and (-0.08,-0.3) .. (-0.02,-0.3)
     .. controls (-0.02,-0.52) and (-0.14,-0.76) .. (-0.36,-0.95)
     .. controls (0.08,-0.84) and (0.32,-0.5) .. (0.32,0.0) -- cycle;}}
\newcommand{\wsemi}{\mathbin{\semiglyph{fill=white,draw=black,line width=0.35pt}}}
\newcommand{\kcomp}{\mathbin{\tikz[baseline=-0.3ex,line join=round,x=1ex,y=1ex]{%
  \path[fill=white,draw=black,line width=0.35pt] (0,0.78) circle (0.3);
  \path[fill=black] (0.32,0.0) arc (0:180:0.32) .. controls (-0.32,-0.24) and (-0.08,-0.3) .. (-0.02,-0.3)
     .. controls (-0.02,-0.52) and (-0.14,-0.76) .. (-0.36,-0.95)
     .. controls (0.08,-0.84) and (0.32,-0.5) .. (0.32,0.0) -- cycle;}}}
\newcommand{\C}{\cat C}

\newcommand{\Supp}{\mathrm{Supp}}
\newcommand{\cop}{\mathrm{copy}}
\newcommand{\del}{\mathrm{del}}

\newcommand{\fan}[1]{\langle #1\rangle}

\newcommand{\PS}{\mathsf{PS}}
\newcommand{\FinStoch}{\mathsf{FinStoch}}

\usetikzlibrary{arrows.meta,decorations.markings,shapes.geometric}
\tikzset{
  loosebar/.style={postaction={decorate,decoration={markings,mark=at position 0.5 with {\draw[-,line width=0.7pt] (0,-4.5pt) -- (0,4.5pt);}}}},
  sd/.style={x=0.5cm,y=0.5cm,line width=0.7pt,baseline={#1*0.5cm-0.25em}},
  sdbox/.style={draw,rectangle,line width=0.6pt,fill=white,inner sep=1.3pt,minimum height=4mm,minimum width=4.6mm,font=\scriptsize},
  sdstate/.style={draw,regular polygon,regular polygon sides=3,line width=0.6pt,fill=white,inner sep=0pt,minimum size=6.2mm,font=\scriptsize},
  sdwidestate/.style={draw,isosceles triangle,isosceles triangle stretches,shape border rotate=90,line width=0.6pt,fill=white,inner sep=0pt,minimum width=9mm,minimum height=4.6mm,font=\scriptsize},
  sdcopy/.style={circle,fill=black,inner sep=0pt,minimum size=3.6pt},
  sddel/.style={circle,fill=black,inner sep=0pt,minimum size=3.6pt},
  sdout/.style={font=\scriptsize,inner sep=1pt,anchor=north,text height=1.5ex,text depth=0.35ex}
}

\newcommand{\sdDagInvA}{\tikz[sd=-3]{
 \node[sdstate] (p) at (0,-0.5) {$\pi$};
 \node[sdbox] (f) at (0,-1.65) {$f$};
 \node[sdcopy] (cp) at (0,-2.4) {};
 \node[sdbox] (b) at (0.95,-3.9) {$f^\dagger_\pi$};
 \node[sdout] (y) at (-0.95,-6) {$Y$};
 \node[sdout] (x) at (0.95,-6) {$X$};
 \draw (p) -- (f); \draw (f) -- (cp);
 \draw (cp) to[out=-150,in=90] (y.north);
 \draw (cp) to[out=-30,in=90] (b.north); \draw (b) -- (x.north);}}
\newcommand{\sdDagInvB}{\tikz[sd=-3]{
 \node[sdstate] (p) at (0,-0.5) {$\pi$};
 \node[sdcopy] (cp) at (0,-1.35) {};
 \node[sdbox] (f) at (-0.95,-3.0) {$f$};
 \node[sdout] (y) at (-0.95,-6) {$Y$};
 \node[sdout] (x) at (0.95,-6) {$X$};
 \draw (p) -- (cp);
 \draw (cp) to[out=-150,in=90] (f.north); \draw (f) -- (y.north);
 \draw (cp) to[out=-30,in=90] (x.north);}}

\tikzset{sdin/.style={font=\scriptsize,inner sep=1pt,anchor=south,text height=1.5ex,text depth=0.35ex},
  sdwide/.style={sdbox,minimum width=9mm}}
\newcommand{\sdCopyAfter}{\tikz[sd=-2]{
 \node[sdin] (x) at (0,0) {$X$};
 \node[sdbox] (f) at (0,-1.2) {$f$};
 \node[sdcopy] (cp) at (0,-2.1) {};
 \node[sdout] (y1) at (-0.8,-4) {$Y$}; \node[sdout] (y2) at (0.8,-4) {$Y$};
 \draw (x.south) -- (f); \draw (f) -- (cp);
 \draw (cp) to[out=-140,in=90] (y1.north); \draw (cp) to[out=-40,in=90] (y2.north);}}
\newcommand{\sdCopyBefore}{\tikz[sd=-2]{
 \node[sdin] (x) at (0,0) {$X$};
 \node[sdcopy] (cp) at (0,-0.9) {};
 \node[sdbox] (f1) at (-0.8,-2.4) {$f$}; \node[sdbox] (f2) at (0.8,-2.4) {$f$};
 \node[sdout] (y1) at (-0.8,-4) {$Y$}; \node[sdout] (y2) at (0.8,-4) {$Y$};
 \draw (x.south) -- (cp);
 \draw (cp) to[out=-140,in=90] (f1.north); \draw (cp) to[out=-40,in=90] (f2.north);
 \draw (f1) -- (y1.north); \draw (f2) -- (y2.north);}}
\newcommand{\sdCondL}{\tikz[sd=-2.5]{
 \node[sdstate] (p) at (0,-0.5) {$\pi$};
 \node[sdcopy] (cp) at (0,-1.35) {};
 \node[sdbox] (f) at (0.95,-3.0) {$f$};
 \node[sdout] (x) at (-0.95,-5) {$X$}; \node[sdout] (y) at (0.95,-5) {$Y$};
 \draw (p) -- (cp);
 \draw (cp) to[out=-150,in=90] (x.north);
 \draw (cp) to[out=-30,in=90] (f.north); \draw (f) -- (y.north);}}
\newcommand{\sdCondR}{\tikz[sd=-2.5]{
 \node[sdstate] (p) at (0,-0.5) {$\pi$};
 \node[sdbox] (f) at (0,-1.65) {$f$};
 \node[sdcopy] (cp) at (0,-2.4) {};
 \node[sdbox] (b) at (-0.95,-3.75) {$f^\dagger_\pi$};
 \node[sdout] (x) at (-0.95,-5) {$X$}; \node[sdout] (y) at (0.95,-5) {$Y$};
 \draw (p) -- (f); \draw (f) -- (cp);
 \draw (cp) to[out=-150,in=90] (b.north); \draw (b) -- (x.north);
 \draw (cp) to[out=-30,in=90] (y.north);}}

\newcommand{\sdLift}{\tikz[sd=-1.6]{
 \node[sdwidestate] (g) at (0,-0.5) {$\gamma$};
 \node[sdout] (a) at (-0.6,-3.2) {$W$}; \node[sdout] (y) at (0.6,-3.2) {$X$};
 \draw ([xshift=-0.3cm]g.south) to[out=-90,in=90] (a.north); \draw ([xshift=0.3cm]g.south) to[out=-90,in=90] (y.north);}}
\newcommand{\sdLiftDelX}{\tikz[sd=-1.6]{
 \node[sdwidestate] (g) at (0,-0.5) {$\gamma$};
 \node[sdout] (a) at (-0.6,-3.2) {$W$}; \node[sddel] (d) at (0.6,-2.0) {};
 \draw ([xshift=-0.3cm]g.south) to[out=-90,in=90] (a.north); \draw ([xshift=0.3cm]g.south) to[out=-90,in=90] (d.north);}}
\newcommand{\sdLiftDelW}{\tikz[sd=-1.6]{
 \node[sdwidestate] (g) at (0,-0.5) {$\gamma$};
 \node[sddel] (d) at (-0.6,-2.0) {}; \node[sdout] (y) at (0.6,-3.2) {$X$};
 \draw ([xshift=-0.3cm]g.south) to[out=-90,in=90] (d.north); \draw ([xshift=0.3cm]g.south) to[out=-90,in=90] (y.north);}}
\newcommand{\sdState}[2]{\tikz[sd=-1.6]{\node[sdstate] (r) at (0,-0.5) {$#1$}; \node[sdout] (a) at (0,-3.2) {$#2$}; \draw (r) -- (a.north);}}
\newcommand{\sdRun}{\tikz[sd=-3.6]{
 \node[sdstate] (r) at (0,-0.5) {$\omega$};
 \node[sdcopy] (c1) at (0,-1.35) {};
 \node[sdbox] (d1) at (0.8,-2.45) {$d_1$};
 \node[sdcopy] (ca) at (-0.8,-3.7) {};
 \node[sdcopy] (cx) at (0.8,-3.7) {};
 \node[sdbox,minimum width=7mm] (d2) at (2.1,-5.3) {$d_2$};
 \node[sdout] (a) at (-0.8,-7.2) {$W$}; \node[sdout] (x) at (0.8,-7.2) {$X$}; \node[sdout] (y) at (2.1,-7.2) {$Y$};
 \draw (r) -- (c1);
 \draw (c1) to[out=-150,in=90] (ca); \draw (ca) -- (a.north);
 \draw (c1) to[out=-30,in=90] (d1.north); \draw (d1) -- (cx); \draw (cx) -- (x.north);
 \draw (ca) to[out=-30,in=90] ([xshift=-0.2cm]d2.north);
 \draw (cx) to[out=-20,in=90] ([xshift=0.2cm]d2.north);
 \draw (d2) -- (y.north);
 \draw[dashed,black!50,line width=0.4pt] (-1.3,0.4) rectangle (1.6,-3.15);
 \node[font=\scriptsize,text=black!60,anchor=south west,inner sep=1.5pt] at (1.6,-3.15) {$\gamma_1$};}}

\newcommand{\tower}[1]{\fbox{\scriptsize$\begin{array}{@{}l@{}}#1\end{array}$}}

\newcommand{\St}{\mathsf{St}}
\newcommand{\Dil}{\mathrm{Dil}}
\newcommand{\B}{\C^{\op}\odot\St}
\newcommand{\D}{\cat B}
\newcommand{\coKl}{\mathrm{co}\mathbb{K}\mathrm{l}}
\DeclareRobustCommand{\CB}{\coKl(\wsemi)(\B,\B)}
\newcommand{\one}{\mathbf 1}

\title[Bayesian Updating with Contextful Arrows]{Bayesian Updating with Contextful Arrows}
\author{Kotaro Kamiya}
\date{November 2026}

\usepackage{multicol}
\begin{document}

\begin{abstract}
Many formulations of Bayesian updating with Markov categories are known, among them the dagger on probability spaces, Bayesian lenses and their dependent version, the recursion of the Bayes filter and conditional composition. A question common to many of them is how to make updating compositional, so that a posterior becomes the next prior; the author's earlier work also raised it, as the relation between sequential and batch updating. This paper gives one answer by composing contextful arrows. The states of a Markov category $\C$ form a family $\St=\C(I,-)$ on $\C^{\op}$, and their dilations, the couplings of a state with the states on another object, form a presheaf $\Dil$ on $\B$. A right leg, a functor from its elements to $\B$, makes $\Dil$ a contextful arrow $\B\lto\B$: taking the marginal on the new object recovers the chain rule of Bayesian lenses, and taking the joint state itself makes each joint state the next state. With the latter, the dilations with environment $Y$ give a monoidal functor $K$ from $\C$ to the monoidal category of contextful arrows on $\B$, whose runs are conditional composites. Through $K$ the symmetry of $\C$ becomes a swap of two dilations, and this swap is a Bayesian inversion. The coherence of $K$ then gives the agreement of sequential and batch updating and recovers the recursion of the Bayes filter, also for hidden Markov models whose transitions and emissions read earlier data. These facts are known; here they follow from one monoidal functor. Two facts are new: the dilations with the channels of data form a contextad, and the dagger on probability spaces is a strict morphism from the contextad of dilations to that of disintegrations.
\end{abstract}

\maketitle
\vfill
\begin{center}
\begin{tikzpicture}[x=10mm,y=10mm,
 mb/.style={draw=black!70,rounded corners=2pt,font=\footnotesize,align=center,fill=black!4,inner sep=3.5pt,text width=40mm,minimum height=13mm},
 mp/.style={->,thick,shorten <=1mm,shorten >=1mm},
 lb/.style={font=\scriptsize,inner sep=1.5pt}]
\node[mb] (L) at (0,0) {\textbf{Dilations}\\ couplings $\gamma\in \Dil_X(\omega)$ of $\omega$ with any state on $X$, a family on $\B$};
\node[mb] (K) at (5.25,0) {\textbf{Contextful arrows}\\ $K(X):=(\Dil_X,j)$, the joint state as the next state; $K\colon\C\to\CB$ is monoidal};
\node[mb] (S) at (10.5,0) {\textbf{Swaps}\\ $s_{X,Y}:=\Phi_{X,Y}\sq K(\sigma_{X,Y})\sq\Phi_{Y,X}^{-1}$ is a Bayesian inversion};
\draw[mp] (L)--(K); \draw[mp] (K)--(S);
\node (r0) at (0.3,-2.4) {a run $(\pi,\gamma_1,\dots,\gamma_n)$};
\node (r1) at (10.2,-2.4) {the run of posteriors};
\node (j0) at (0.3,-4.6) {one joint state};
\node (j1) at (10.2,-4.6) {the batch posterior};
\draw[mp] (r0)--node[above,lb]{sequential: $S_1\sq\cdots\sq S_n$}(r1);
\draw[mp] (j0)--node[below,lb]{batch: $K(\sigma)$}(j1);
\draw[mp] (r0)--node[left,lb]{$\Phi$}(j0);
\draw[mp] (r1)--node[right,lb]{$\Phi$}(j1);
\node[lb] at (5.25,-3.5) {$=$ by the coherence of $K$};
\end{tikzpicture}
\end{center}
\vfill
\begin{center}\begin{minipage}{0.86\textwidth}\small The paper in one picture. The dilations of states form contextful arrows, and with the joint state as the next state they give a monoidal functor $K$ whose swaps are Bayesian inversions. A run of $K$ is sequential updating; its comparison $\Phi$ collapses it into one joint state, and the square, the coherence of $K$ (Lemma~\ref{lem:coh}), says that sequential and batch updating agree (Theorem~\ref{thm:seq}).\end{minipage}\end{center}
\vfill
\clearpage
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\begin{figure}[h!]\centering
\begin{tikzpicture}[x=9.5mm,y=9.5mm,
 box/.style={draw=black!70,rounded corners=2pt,font=\footnotesize,align=center,fill=white,text width=33mm,minimum height=9mm,inner sep=2.5pt},
 thk/.style={box,very thick},
 band/.style={fill=black!5,draw=none,rounded corners=2pt},
 lab/.style={font=\scriptsize,text=black!60,anchor=north east},
 dep/.style={->,thick,rounded corners=3pt}]
 \foreach \t/\b/\s in {0.8/-0.8/prelim,-1.2/-2.8/lifts,-3.2/-4.8/K,-5.2/-7.35/updating,-7.65/-8.8/data,-9.2/-13.1/ps}
  {\fill[band] (-7.4,\t) rectangle (8.3,\b); \node[lab] at (8.25,\t-0.05) {\S\ref*{sec:\s}};}
 \node[box] (ctx) at (-4.5,0) {Contextful arrows\\Def.~\ref{def:ctx}, Lem.~\ref{lem:monoidal}};
 \node[box] (inv) at (4.5,0) {Conditionals and inversion\\Defs.~\ref{def:as}, \ref{def:relinv}};
 \node[box] (lft) at (0,-2) {Couplings and dilations\\Prop.~\ref{prop:kernel}, \ref{prop:section}, Def.~\ref{def:feet}};
 \node[thk] (K) at (0,-4) {The monoidal functor $K$\\Thm.~\ref{thm:K}};
 \node[box] (run) at (-4.5,-4) {Runs\\Prop.~\ref{prop:runs}};
 \node[box] (lcat) at (4.5,-4) {Channels of data\\Prop.~\ref{prop:liftcat}};
 \node[box] (swp) at (4.5,-6) {Swaps are inversions\\Prop.~\ref{prop:swap}};
 \node[box] (coh) at (0,-6) {Coherence of the swaps\\Lem.~\ref{lem:coh}};
 \node[thk] (seq) at (-4.5,-6) {Sequential and batch\\Thm.~\ref{thm:seq}, Ex.~\ref{ex:coin}};
 \node[box] (flt) at (-4.5,-8.25) {The Bayes filter\\Prop.~\ref{prop:filter}, Rem.~\ref{rem:virgo}};
 \node[box] (dat) at (0,-8.25) {Updating at data\\Prop.~\ref{prop:data}, Rem.~\ref{rem:pj}};
 \node[box] (dis) at (4.5,-10.3) {Disintegrations\\Props.~\ref{prop:dis}, \ref{prop:rev}};
 \node[box] (sum) at (0,-10.3) {Sequential sums\\Prop.~\ref{prop:distel}};
 \node[box] (dbl) at (4.5,-12.3) {Dependent Bayesian lenses\\Prop.~\ref{prop:support}, Rem.~\ref{rem:dbl}};
 \node[box] (dag) at (0,-12.3) {The dagger as a morphism\\Prop.~\ref{prop:dagmor}};
 \draw[dep] (ctx.south) |- (lft.west);
 \draw[dep] (inv.south) |- (lft.east);
 \draw[dep] (lft) -- (K);
 \draw[dep] (K) -- (run);
 \draw[dep] (K) -- (lcat);
 \draw[dep] (K.south east) -- (swp.north west);
 \draw[dep] (inv.east) -| (6.9,-6) -- (swp.east);
 \draw[dep] (swp) -- (coh);
 \draw[dep] (coh) -- (seq);
 \draw[dep] (run.west) -| (-6.9,-8.25) -- (flt.west);
 \draw[dep] (seq) -- (flt);
 \draw[dep] (seq.south) |- (-2.25,-7.1) -| (dat.north);
 \draw[dep] (-2.25,-7.1) -- (-2.25,-9.35) -| (sum.north);
 \draw[dep] (lft.south east) |- (7.4,-2.75) |- (dis.east);
 \draw[dep] (dis) -- (sum);
 \draw[dep] (dis) -- (dbl);
 \draw[dep] (dis.south west) -- (dag.north east);
 \draw[dep] (dag) -- (dbl);
 \draw[dep] (swp.south) |- (6.6,-6.9) |- (dbl.east);
\end{tikzpicture}
\caption{The dependencies among the main definitions and results. An arrow means that the proof of its target uses its source, and arrows implied by composition are omitted. The bands are Sections~\ref{sec:prelim}--\ref{sec:ps}, and thick boxes are the theorems.}\label{fig:map}
\end{figure}
\FloatBarrier

\section{Introduction}

\subsection{The question}

Let $\C$ be a Markov category, $\pi\colon I\to X$ a state and $f\colon X\to Y$ a channel. A Bayesian inversion $f^\dagger_\pi\colon Y\to X$ depends on the prior $\pi$, and inversions compose by the chain rule $(f\sq g)^\dagger_\pi\sim_{\pi\sq f\sq g}g^\dagger_{\pi\sq f}\sq f^\dagger_\pi$ up to almost sure equality \cite{CJ19,Smi20}.
Many formulations of Bayesian updating organise this rule, among them the dagger on the category $\PS_{\C}$ of probability spaces \cite{KW21,Fri20}, Bayesian lenses and their dependent version \cite{Smi20,BH22,BHS23}, the recursion of the Bayes filter \cite{FKMSW24}, machines whose states are priors \cite{VBM21,Vir23,BV26} and conditional composition \cite{DLRS25}.
A question common to many of them is how to make updating compositional, so that a posterior becomes the next prior, and how sequential updating, one datum at a time, then relates to batch updating on all data at once; Kamiya and Welliaveetil left it open beyond finite examples \cite{KW21}. In a Bayesian lens $(f,f^\sharp)$, for instance, the prior is the index $\pi$ of the backward part $f^\sharp_\pi$, fixed before the data and moved only by $\pi\mapsto\pi\sq g$ along a channel $g$, so the posterior $y\sq f^\dagger_\pi$ at a deterministic state $y\colon I\to Y$ is not a pushforward of $\pi$ and never becomes the index of the next backward part. Ordinary lenses do not help, because composing lenses copies the input, and
\[
\sdCopyAfter\ \neq\ \sdCopyBefore
\]
in general: copying is natural only for deterministic channels.

\subsection{Contributions}

The answer of this paper is one monoidal functor. The states of $\C$ form the family $\St=\C(I,-)$ on $\C^{\op}$, and the dilations of a state $\omega$ with environment $X$, the couplings of $\omega$ with the states on $X$, form a family $\Dil_X$ on $\B$ (Section~\ref{sec:lifts}). The existence of conditionals, the equation of Bayes, says that a coupling disintegrates along each of its marginals, and an inversion is the other disintegration of the same coupling (Proposition~\ref{prop:kernel}); the results below follow from this axiom by the structure, with little computation. A right leg, a functor from its elements to $\B$, makes $\Dil_X$ a contextful arrow $\B\lto\B$ in the sense of Capucci and Myers \cite{CM24}: the marginal $m$ on $X$ recovers the chain rule of Bayesian lenses (Table~\ref{tab:feet}, Proposition~\ref{prop:rev}(iii)), and the joint state $j$ itself makes each joint state the next state. Section~\ref{sec:K} shows that $K(X):=(\Dil_X,j)$ is a monoidal functor $K\colon\C\to\CB$ into the contextful arrows on $\B$ (Theorem~\ref{thm:K}), whose elements are runs of sequential updating (Proposition~\ref{prop:runs}). Section~\ref{sec:updating} conjugates $K(\sigma_{X,Y})$ by the comparisons $\Phi$ of $K$: the swap is a Bayesian inversion (Proposition~\ref{prop:swap}), and the coherence of $K$ gives the agreement of sequential and batch updating (Theorem~\ref{thm:seq}). Section~\ref{sec:data} plugs in data and recovers the recursion of the Bayes filter, also with feedback (Proposition~\ref{prop:filter}), and Section~\ref{sec:ps} reads the same run almost surely in $\PS_{\C}$, where the disintegrations form a contextad (Propositions~\ref{prop:dis} and~\ref{prop:distel}). Two results are new: the dilations with the channels of data form a contextad whose right leg gives the second components of the cells $K(g)$ (Proposition~\ref{prop:liftcat}), and the dagger on $\PS_{\C}$ is a strict morphism of contextads from the dilations to the disintegrations (Proposition~\ref{prop:dagmor}). Figure~\ref{fig:map} shows how the results depend on each other. The three semicolons of this paper treat the prior differently: the black semicolon $\sq$ fixes $\pi$ and pushes it forward to $\pi\sq f$, the white semicolon $\wsemi$, the dependent sum, keeps what the first part produced and lets the second part read it, and the white and black semicolon $\kcomp$, the monoidal product (Lemma~\ref{lem:monoidal}), reads the second family at the image of the right leg of the first, so that with $j$ each posterior joint state is passed on as the next state. The equation of Theorem~\ref{thm:seq} and the content of Proposition~\ref{prop:swap} are known; the paper derives both from the coherence of $K$, and concerns the structure that yields known results, in the manner of abstract nonsense.

\subsection{Related work}\label{sec:related}

Table~\ref{tab:related} lists the known formulations and where they arise in this paper.

\begin{table}[htb]\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{22mm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{46mm}@{}}
\toprule
Topic & Known & Here\\
\midrule
Bayesian lenses & Compose by the chain rule \cite[Thm.~5.2]{Smi20}, \cite[Thm.~4.3.14]{Smi22}; inversion is not monoidal \cite[Rem.~4.3.18]{Smi22} & The marginal $m$ (Proposition~\ref{prop:section}, Table~\ref{tab:feet}); $K$ sends $\otimes$ to $\kcomp$ (Theorem~\ref{thm:K}), not to a parallel product\\
Probability spaces & The dagger on $\PS_{\C}$ \cite[Rem.~13.10]{Fri20}, \cite{KW21}; disintegrating in the other direction \cite[Sec.~3, Cor.~5.6]{CJ19}; pushing a coupling along the permutation \cite[Sec.~3.3, Thm.~2]{CDDG17} & The contextad of disintegrations (Proposition~\ref{prop:dis}), and the dagger as a morphism of contextads (Proposition~\ref{prop:dagmor}); the swap (Proposition~\ref{prop:swap})\\
Conditional composition & Keeps the intermediate outputs, associative and unital \cite[Def.~2.3, Prop.~2.5]{DLRS25} & The runs of $K$ (Proposition~\ref{prop:runs})\\
Sequential and batch & Double conditionals are conditionals \cite[Lemma~11.11]{Fri20}, and conditioning commutes with composition \cite[Lemma~11.12]{Fri20}; measure-theoretically for supervised models \cite[Thm.~3.1]{Le25}; left open beyond finite examples \cite[Secs.~4.1--4.2, Rem.~4.6]{KW21}; finite Pearl updates \cite[Lemma~4.1(2), Prop.~4.3(3)]{Jac19} & The coherence of $K$ (Theorem~\ref{thm:seq})\\
Bayes filter & Its recursion computes the batch conditional \cite[Prop.~4.2, 4.7]{FKMSW24}, also with feedback, in the stochastic category \cite[Def.~4.1, Thm.~4.6]{BK26}; the states of a machine as priors updated by filtering \cite[Def.~2]{VBM21}; filtering as a right adjoint, from unifilar machines \cite[Thm.~2.7]{Vir23}, and unifilarisation as a coalgebraic determinisation \cite[Thm.~23]{BV26} & Recovered by swaps, also with feedback (Proposition~\ref{prop:filter}); the sequential updates as states of the filter (Remark~\ref{rem:virgo})\\
Dependent Bayesian lenses & Backward objects depend on the state \cite[Sec.~4, Prop.~15]{BH22}, \cite[Def.~15, Prop.~21]{BHS23}; joint priors set aside \cite[Rem.~5.2.13]{Smi22}; updating in $\PS_{\C}$ is not a process \cite[Rem.~23]{BHS23} & Not as a category; their canonical inversion (Remark~\ref{rem:dbl}); with $j$ a dilation is again a state\\
\bottomrule
\end{tabularx}
\vspace{1ex}
\caption{Known formulations and results, and where they arise in this paper.}\label{tab:related}
\end{table}

\section{Preliminaries}\label{sec:prelim}

\subsection{Markov categories}\label{sec:markov}

Composition $f\sq g$ is diagrammatic, $f$ then $g$, also for functors and natural transformations. A natural transformation is named without indices, and its components carry them. String diagrams of channels run top to bottom and draw a state as a triangle, a channel as a box, and copy and delete as dots. In a symmetric monoidal category an equation holds if and only if it holds up to isomorphism of diagrams \cite{JS91,Sel11},
and every Markov category is comonoid equivalent to a strict one \cite[Thm.~10.17]{Fri20}. Hence the diagrams prove equations in every Markov category, and the propositions below take $\C$ strict, which loses no generality.

\begin{definition}[Markov categories, \cite{Fri20}]\label{def:markov}
A \emph{Markov category} is a symmetric monoidal category $(\C,\otimes,I)$ with a commutative comonoid $(\cop_X,\del_X)$ on every object $X$, compatible with $\otimes$, such that $\del$ is natural in $X$. Its morphisms are \emph{channels}, a channel $\pi\colon I\to X$ is a \emph{state} on $X$, and $\fan{f_1,\dots,f_n}:=\cop^{(n)}\sq(f_1\otimes\cdots\otimes f_n)$ for channels with a common domain, with $\cop^{(n)}$ the $n$-fold copy. The symmetry is the natural isomorphism $\sigma\colon(-)\otimes(=)\Rightarrow(=)\otimes(-)$ in both variables, with components $\sigma_{X,Y}\colon X\otimes Y\to Y\otimes X$. Fritz calls it $\mathrm{swap}_{X,Y}$, whereas a swap in this paper is the cell of Definition~\ref{def:swap}.
\end{definition}

Naturality of $\del$ makes $I$ terminal. For a state $\gamma$ on $W\otimes X$, its \emph{marginal} on $W$ is $\gamma\sq(\id_W\otimes\del_X)$.

\begin{definition}[Almost sure equality and conditionals, \cite{Fri20}]\label{def:as}
Let $\C$ be a Markov category.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Almost sure equality.} For a state $\pi$ on $X$ and $g,g'\colon X\to Z$, $g\sim_\pi g'$ when $\pi\sq\fan{\id_X,g}=\pi\sq\fan{\id_X,g'}$.
\item \emph{Conditionals.} For a state $\gamma$ on $W\otimes X$ with marginal $\omega$ on $W$, a conditional of $X$ given $W$ is $d\colon W\to X$ with $\gamma=\omega\sq\fan{\id_W,d}$, and $\C$ \emph{has conditionals} when every such $\gamma$ has one. Conditionals of other outputs are taken after the symmetry that brings the conditioned outputs to the left.
\end{enumerate}
\end{definition}

\begin{definition}[Inversion at a state]\label{def:relinv}
Let $\pi\colon I\to X$ and $f\colon X\to Y$. An \emph{inversion of $f$ at $\pi$} is $f^\dagger_\pi\colon Y\to X$ with
\begin{equation}\label{eq:relinv}
\pi\sq\fan{f,\id_X}=\pi\sq f\sq\fan{\id_Y,f^\dagger_\pi},\qquad\text{that is,}\qquad \sdDagInvB\ =\ \sdDagInvA
\end{equation}
\end{definition}

An inversion of $f$ at $\pi$ is the Bayesian inversion of Cho and Jacobs and of Fritz \cite[Sec.~3]{CJ19}, \cite[Rem.~13.10]{Fri20}: it is a conditional of $X$ given $Y$ for the joint state $\pi\sq\fan{f,\id_X}$. Hence any two inversions of $f$ at $\pi$ agree $\sim_{\pi\sq f}$ \cite[Prop.~13.7]{Fri20}, and deleting $Y$ in \eqref{eq:relinv} gives $\pi\sq f\sq f^\dagger_\pi=\pi$. After the symmetry of the outputs, \eqref{eq:relinv} is the conditionals equation
\begin{equation}\label{eq:cond}
\pi\sq\fan{\id_X,f}=(\pi\sq f)\sq\fan{f^\dagger_\pi,\id_Y},\qquad\text{that is,}\qquad\sdCondL\ =\ \sdCondR
\end{equation}
is the root of this paper: one joint state, two conditionals.

The \emph{dependent sum} of channels $c\colon W\to X$ and $d\colon W\otimes X\to Y$ is
\[
c\wsemi d:=\fan{\id_W,c}\sq\fan{\del_W\otimes\id_X,d}\colon W\to X\otimes Y,
\]
which keeps the output of $c$ and feeds both $W$ and it to $d$; it is the conditional composition of \cite[Def.~2.3]{DLRS25}, and it satisfies
\begin{equation}\label{eq:dsum}
\fan{\id_W,c\wsemi d}=\fan{\id_W,c}\sq\fan{\id_{W\otimes X},d},
\end{equation}
and its unit and associativity laws \cite[Prop.~2.5]{DLRS25}. The same white semicolon is the dependent sum of families in Section~\ref{sec:ctx}, and Proposition~\ref{prop:dis} shows that the two agree on disintegrations.

\subsection{Contextful arrows}\label{sec:ctx}

A \emph{family} on a category $\D$ is here a presheaf $F\colon\D^{\op}\to\Set$ of large sets, and $\D\odot F$ is its category of elements: objects $(b,x)$ with $x\in F(b)$, and a morphism $(b',x')\to(b,x)$ is $u\colon b'\to b$ with $F(u)(x)=x'$. Its projection $\int F\colon\D\odot F\to\D$ is a discrete fibration. With the dependent sum $(F\wsemi G)(b):=\Sigma_{x\in F(b)}G(b,x)$ of $F$ and a family $G$ on $\D\odot F$, the families on all categories form a contextad on $\sCat$ in the sense of Capucci and Myers \cite{CM24}, and $\int(F\wsemi G)\cong\int G\sq\int F$ over $\D$ by $\delta\colon\D\odot(F\wsemi G)\to(\D\odot F)\odot G$. The semicolons $\wsemi$ and $\kcomp$ are those of \cite[Ex.~4.1]{Kam26}.

\begin{definition}[Contextful arrows, \cite{CM24}]\label{def:ctx}
For categories $\D$ and $\D'$, a \emph{contextful arrow} $(F,f)\colon\D\lto\D'$ is a family $F$ on $\D$ and a functor $f\colon\D\odot F\to\D'$, the right leg of a span with left leg $\int F$. The category $\coKl(\wsemi)(\D,\D')$ has these spans as objects and, as morphisms, the 2-cells between them in the 3-category of spans with a fibred left leg of Capucci and Myers, a tricategory in \cite[Sec.~1.3]{CM24}: it is the underlying category of the full sub-2-category, on these spans, of the hom 2-category from $\D$ to $\D'$. Its morphisms, the \emph{cells} $(\theta,\varphi)\colon(F,f)\Rightarrow(F',f')$, are the right-colax maps of spans: a natural transformation $\theta\colon F\Rightarrow F'$, which gives the functor $\D\odot\theta\colon\D\odot F\to\D\odot F'$ over $\D$, and a natural transformation $\varphi\colon(\D\odot\theta)\sq f'\Rightarrow f$ between the right legs.
\end{definition}

\begin{figure}[htb]\centering
\begin{tikzcd}[column sep=tiny,row sep=small]
 && \D\odot(F\wsemi f^*G)\arrow[dl]\arrow[dr]\arrow[dd,phantom,"\rotatebox{-45}{$\lrcorner$}" very near start] && \\
 & \D\odot F\arrow[dl]\arrow[dr,"f"] && \D'\odot G\arrow[dl]\arrow[dr,"g"] & \\
 \D && \D' && \D''
\end{tikzcd}\hspace{6mm}
\begin{tikzcd}[column sep=large,row sep=normal]
 & \D\odot F\arrow[dl]\arrow[dr,"f",""'{name=f}]\arrow[dd,"\D\odot\theta"'] & \\
 \D && \D'\\
 & \D\odot F'\arrow[ul]\arrow[ur,"f'"',""{name=fp}] &
 \arrow[Rightarrow,from=fp,to=f,shorten=2mm,"\varphi"']
\end{tikzcd}
\caption{In $\Cat$. Left: the span of $(F,f)\protect\kcomp(G,g)$, whose elements $(b,x,y)$ form the pullback of $f$ and $\int G$. Right: a cell $(\theta,\varphi)\colon(F,f)\Rightarrow(F',f')$, strict on the left legs and with $\varphi\colon(\D\odot\theta)\sq f'\Rightarrow f$ on the right legs.}\label{fig:ctx}
\end{figure}

The cells are the 2-cells of that 3-category between such spans: the left leg is mapped on the nose and the right leg up to $\varphi$ (Figure~\ref{fig:ctx}). The contextful arrows $\D\lto\D'$ are the loose morphisms of the double category of contextful arrows of Capucci and Myers \cite[Def.~3.17]{CM24}, whose globular cells are the cells with $\varphi$ an identity; the monoidal functor of Section~\ref{sec:K} needs the right-colax cells, because its action on channels moves the right leg. This paper uses only $\D'=\D$.

\begin{lemma}[The monoidal product, {\cite[Lemma~3.11]{CM24}, \cite[Def.~2.5, Ex.~4.1]{Kam26}}]\label{lem:monoidal}
Composition of spans restricts to functors
\begin{align*}
&\kcomp\colon\coKl(\wsemi)(\D,\D')\times\coKl(\wsemi)(\D',\D'')\to\coKl(\wsemi)(\D,\D''),\\
&(F,f)\kcomp(G,g)=\bigl(F\wsemi f^*G,\ \delta\sq\odot(f,\id)\sq g\bigr),
\end{align*}
where $f^*G:=f^{\op}\sq G$ is the base change of $G$ along $f$, so that $(F\wsemi f^*G)(b)=\{(x,y)\mid x\in F(b),\ y\in G(f(b,x))\}$, and $\odot(f,\id)\colon(\D\odot F)\odot f^*G\to\D'\odot G$ is the pullback of $f$ along $\int G$; on cells, $\kcomp$ restricts the second family along the second component of the first cell and composes the right legs. Hence the category $\coKl(\wsemi)(\D,\D)$ of contextful arrows on $\D$ is a monoidal category $(\coKl(\wsemi)(\D,\D),\kcomp,(\one,\varepsilon))$ with unit $\one(b):=\{\ast\}$ and $\varepsilon:=\int\one$, an isomorphism. Its associator $((F,f)\kcomp(G,g))\kcomp(H,h)\Rightarrow(F,f)\kcomp((G,g)\kcomp(H,h))$ and its unitors $(\one,\varepsilon)\kcomp(F,f)\Rightarrow(F,f)$ and $(F,f)\kcomp(\one,\varepsilon)\Rightarrow(F,f)$ are those of the dependent sum $\wsemi$ on the first components, and all three are natural in each contextful arrow and have identities as second components.
\end{lemma}

A \emph{monoidal functor} is pseudo here: its comparisons are invertible but need not be identities, and no tensorial strength occurs in this paper.

\section{Couplings and dilations}\label{sec:lifts}

From now on $\C$ is a strict Markov category with conditionals.

\begin{definition}[Couplings and dilations]\label{def:lifts}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{The base.} $\B$, the category of elements of the family $\St:=\C(I,-)$ on $\C^{\op}$, the opposite of the coslice $I/\C$. Its objects are the states $\omega\colon I\to W$, and a morphism $\omega'\to\omega$ from a state $\omega'$ on $W'$ is a channel $u\colon W\to W'$ with $\omega\sq u=\omega'$.
\item \emph{Couplings.} For states $\omega$ on $W$ and $\nu$ on $X$, the \emph{couplings} of $\omega$ and $\nu$ are the states with these two marginals,
\[
\mathrm{Coupl}(\omega,\nu):=\{\gamma\colon I\to W\otimes X\mid\gamma\sq(\id_W\otimes\del_X)=\omega,\ \gamma\sq(\del_W\otimes\id_X)=\nu\},
\]
the Fr\'echet class of $\omega$ and $\nu$~\cite{Fre51}. Along morphisms $u\colon\omega\to\omega'$ and $g\colon\nu\to\nu'$ of $I/\C$, $\gamma\mapsto\gamma\sq(u\otimes g)$ makes $\mathrm{Coupl}$ a functor $I/\C\times I/\C\to\Set$, by naturality of $\del$.
\item \emph{Dilations.} Currying the second variable, $\mathrm{Coupl}(\omega,-)$ is a family on $\B$, and the \emph{dilations} of $\omega$ are the objects of its category of elements $\B\odot\mathrm{Coupl}(\omega,-)$: the states $\gamma$ on $W\otimes X$ with marginal $\omega$, for objects $X$, the \emph{environments} \cite[Def.~1.11]{FGHLPS23}. With environment $X$ they form
\[
\Dil_X(\omega):=\Sigma_{\nu\in\C(I,X)}\mathrm{Coupl}(\omega,\nu)=\{\gamma\colon I\to W\otimes X\mid\gamma\sq(\id_W\otimes\del_X)=\omega\},
\]
a family on $\B$ by the first variable of $\mathrm{Coupl}$, with $\Dil_X(u)(\gamma)=\gamma\sq(u\otimes\id_X)$.
\item \emph{All dilations.} $\Dil(\omega):=\coprod_{X\in\C}\Dil_X(\omega)$, with the same action.
\end{enumerate}
\end{definition}

The sum in $\Dil$ runs over the objects of $\C$ only. Beyond the axioms of a Markov category, the results below rest on the existence of conditionals, and Proposition~\ref{prop:support} adds its own hypothesis of supports.

\begin{figure}[t]\centering
$\sdLiftDelX\ =\ \sdState{\omega}{W}\qquad\qquad m(\omega,\gamma)=\ \sdLiftDelW\qquad\qquad j(\omega,\gamma)=\ \sdLift$
\caption{In $\C$. A dilation $\gamma\in \Dil_X(\omega)$ has marginal $\omega$ (left); $m$ deletes $W$, and $j$ is $\gamma$ itself (right).}\label{fig:feet}
\end{figure}

\begin{table}[tb]\centering
\begin{tabular}{@{}lll@{}}
\toprule
 & $(\Dil_Y,m)\kcomp(\Dil_Z,m)$ & $(\Dil_Y,j)\kcomp(\Dil_Z,j)$\\
\midrule
read at & $\pi\sq f$ & $\gamma_1$\\
element at $\pi$ & $(\gamma_1,\gamma_2')$ & $(\gamma_1,\gamma_2)$\\
to one dilation & conditional product on $Y$, delete $Y$ & the last dilation\\
result & $\pi\sq\fan{\id_X,f\sq g}\in \Dil_Z(\pi)$ & $\gamma_2\in \Dil_{Y\otimes Z}(\pi)$\\
inversion & $(f\sq g)^\dagger_\pi\sim_{\pi\sq f\sq g}g^\dagger_{\pi\sq f}\sq f^\dagger_\pi$, at each step & one inversion, at the end\\
\bottomrule
\end{tabular}
\vspace{1ex}
\caption{The two monoidal products at a state $\pi$ on $X$, for $f\colon X\to Y$ and $g\colon Y\to Z$. The conditional product of $(\gamma_1,\gamma_2')$ over $Y$ is $\pi\sq\fan{\id_X,f\sq\fan{\id_Y,g}}$, the dependent sum of Proposition~\ref{prop:rev}(ii), and deleting $Y$ reads off the chain rule of Bayesian lenses (Proposition~\ref{prop:rev}(iii)).}\label{tab:feet}
\end{table}

\begin{proposition}[Couplings as channels, two ways]\label{prop:kernel}
Let $\omega$ be a state on $W$ and $\nu$ a state on $X$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Two disintegrations.} $[d]_\omega\mapsto\omega\sq\fan{\id_W,d}$ is a bijection from the classes modulo $\sim_\omega$ of the channels $d\colon W\to X$ with $\omega\sq d=\nu$ onto $\mathrm{Coupl}(\omega,\nu)$, and $\nu\sq\fan{-,\id_X}$ is one from the classes modulo $\sim_\nu$ of the channels $e\colon X\to W$ with $\nu\sq e=\omega$ \cite[Thm.~5.5]{CJ19}, \cite[Prop.~13.9(b)]{Fri20}. Summing over $\nu$, the first gives a bijection from all classes $[d]_\omega$ of channels $d\colon W\to X$ onto $\Dil_X(\omega)$.
\item \emph{Inversion.} The composite bijection sends $[d]_\omega$ to the class of an inversion of $d$ at $\omega$: an inversion is the other disintegration of the same coupling.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) A conditional of $X$ given $W$ of a coupling gives a preimage, and two preimages agree $\sim_\omega$ by Definition~\ref{def:as}(i); the marginal on $X$ of $\omega\sq\fan{\id_W,d}$ is $\omega\sq d$ by naturality of $\del$. The second bijection is the first after the symmetry. (ii) $\omega\sq\fan{\id_W,d}=\nu\sq\fan{e,\id_X}$ with $\nu=\omega\sq d$ is~\eqref{eq:cond} for $e=d^\dagger_\omega$.
\end{proof}

\begin{proposition}[Bayesian lenses as sections]\label{prop:section}
Let $f\colon X\to Y$ be a channel.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{A coupling.} At a state $\pi$ on $X$, the lens component $(f,f^\dagger_\pi)$ of a Bayesian lens whose backward part is an inversion is the pair of disintegrations of the coupling $\pi\sq\fan{\id_X,f}=(\pi\sq f)\sq\fan{f^\dagger_\pi,\id_Y}$ of $\pi$ and $\pi\sq f$, a dilation in $\Dil_Y(\pi)$, and every almost sure choice of $f^\dagger_\pi$ gives this coupling.
\item \emph{A section.} Bundled over all states, the lens $(f,f^\sharp)$ with $f^\sharp_\pi=f^\dagger_\pi$ determines $(\pi\sq\fan{\id_X,f})_\pi\in\Pi_{\pi\in\C(I,X)}\Dil_Y(\pi)$, a section of the projection $\Sigma_\pi \Dil_Y(\pi)\to\C(I,X)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) is Proposition~\ref{prop:kernel} for $d=f$ and $\omega=\pi$. (ii) follows by taking (i) at every $\pi$.
\end{proof}

\begin{definition}[Marginal and joint]\label{def:feet}
The family $\Dil_X$ has two right legs $\B\odot \Dil_X\to\B$:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{the marginal} $m(\omega,\gamma):=\gamma\sq(\del_W\otimes\id_X)$, the state $\nu$ with $\gamma\in\mathrm{Coupl}(\omega,\nu)$, with $m(u):=\id_X$;
\item \emph{the joint} $j(\omega,\gamma):=\gamma$, a state on $W\otimes X$, with $j(u):=u\otimes\id_X$.
\end{enumerate}
\end{definition}

Both are functors: $m(u)$ is a morphism because $\Dil_X(u)$ keeps the marginal on $X$ (Definition~\ref{def:lifts}(iii)), and $j(u)$ is one by the definition of $\Dil_X(u)$. Hence $(\Dil_X,m)$ and $(\Dil_X,j)$ are contextful arrows $\B\lto\B$ (Figure~\ref{fig:feet}), and Table~\ref{tab:feet} compares their monoidal products at $\pi$ for $\gamma_1:=\pi\sq\fan{\id_X,f}$, $\gamma_2':=(\pi\sq f)\sq\fan{\id_Y,g}$ and $\gamma_2:=\gamma_1\sq\fan{\id_{X\otimes Y},\del_X\otimes g}$. The \emph{conditional product} of $\gamma_1$ and $\gamma_2'$ over $Y$ is the state $(\pi\sq f)\sq\fan{f^\dagger_\pi,\id_Y,g}$ on $X\otimes Y\otimes Z$, which has marginals $\gamma_1$ and $\gamma_2'$ and makes $X$ and $Z$ independent given $Y$ \cite[(12.3)]{Fri20}; it does not depend on the choice of $f^\dagger_\pi$.

\section{The monoidal functor of dilations}\label{sec:K}

\begin{definition}[The functor $K$]\label{def:K}
For an object $X$, $K(X):=(\Dil_X,j)\colon\B\lto\B$. For a channel $g\colon X\to X'$, $K(g)\colon K(X)\Rightarrow K(X')$ is the cell that sends a dilation $\gamma$ of a state $\omega$ on $W$ to $\gamma\sq(\id_W\otimes g)$, with second component $\id_W\otimes g\colon j(\omega,\gamma\sq(\id_W\otimes g))\to j(\omega,\gamma)$, the morphism of $\B$ given by the channel $\id_W\otimes g\colon W\otimes X\to W\otimes X'$.
\end{definition}

Both components are natural since $(u\otimes\id_X)\sq(\id_{W'}\otimes g)=(\id_W\otimes g)\sq(u\otimes\id_{X'})$, $\gamma\sq(\id_W\otimes g)$ is again a dilation of $\omega$ by naturality of $\del$, and $\id_W\otimes g$ is a morphism $\gamma\sq(\id_W\otimes g)\to\gamma$ of $\B$ by its definition. The second component is not an identity, which is why $\CB$ has right-colax cells.

\begin{table}[tb]\centering
\begin{tabular}{@{}llll@{}}
\toprule
 & datum & on dilations at $\omega$ & second component\\
\midrule
object & $K(X)$ & $\Dil_X(\omega)$, right leg $j$ & \\
channel $g\colon X\to X'$ & $K(g)$ & $\gamma\mapsto\gamma\sq(\id_W\otimes g)$ & $\id_W\otimes g$\\
symmetry & $K(\sigma_{X,Y})$ & $\gamma\mapsto\gamma\sq(\id_W\otimes\sigma_{X,Y})$ & $\id_W\otimes\sigma_{X,Y}$\\
comparison on $\otimes$ & $\Phi_{X,Y}$ & $(\gamma,\gamma')\mapsto\gamma'$ & identity\\
its inverse & $\Phi_{X,Y}^{-1}$ & $\gamma'\mapsto(\gamma'\sq(\id_{W\otimes X}\otimes\del_Y),\gamma')$ & identity\\
comparison on $I$ & $\iota$ & $\ast\mapsto\omega\in \Dil_I(\omega)=\{\omega\}$ & identity\\
unit of $(\Dil,j)$ & $\eta$ & $\ast\mapsto(I,\omega)$ & identity\\
product of $(\Dil,j)$ & $\mu$ & $((X,\gamma),(Y,\gamma'))\mapsto(X\otimes Y,\gamma')$ & identity\\
\bottomrule
\end{tabular}
\vspace{1ex}
\caption{The monoidal functor $K$ and the monoid of dilations, on dilations $\gamma\in \Dil_X(\omega)$ and $\gamma'\in \Dil_Y(\gamma)$ of a state $\omega$ on $W$.}\label{tab:K}
\end{table}

\begin{theorem}[Dilations form a monoidal functor]\label{thm:K}
The data of Table~\ref{tab:K} form a monoidal functor $K\colon\C\to\CB$ with comparisons $\Phi\colon K(-)\kcomp K(=)\Rightarrow K({-}\otimes{=})$, natural in both variables with components $\Phi_{X,Y}\colon K(X)\kcomp K(Y)\Rightarrow K(X\otimes Y)$, and $\iota\colon(\one,\varepsilon)\Rightarrow K(I)$, and a monoid $((\Dil,j),\eta,\mu)$ in the same category with unit $\eta\colon(\one,\varepsilon)\Rightarrow(\Dil,j)$ and product $\mu\colon(\Dil,j)\kcomp(\Dil,j)\Rightarrow(\Dil,j)$, where $\mu$ restricts on the summands to $\Phi$.
\end{theorem}
\begin{proof}
\emph{Functor.} $K(\id_X)$ is the identity cell and $K(g)\sq K(g')=K(g\sq g')$, since $(\id_W\otimes g)\sq(\id_W\otimes g')=\id_W\otimes(g\sq g')$ on both components. \emph{Comparison on $\otimes$.} Marginalising a state on $W\otimes X\otimes Y$ to $W$ is marginalising it to $W\otimes X$ and then to $W$. A fibre of a composite map is the dependent sum of the fibres, so the fibre $\Dil_{X\otimes Y}(\omega)$ at $\omega$ is the sum over $\gamma\in \Dil_X(\omega)$ of the fibres $\Dil_Y(\gamma)=\Dil_Y(j(\omega,\gamma))$, which is $(\Dil_X\wsemi j^*\Dil_Y)(\omega)$; $\Phi_{X,Y}$ is this identification, which sends $(\gamma,\gamma')$ to $\gamma'$. Both marginalisations commute with $-\sq(u\otimes\id_{X\otimes Y})$, so $\Phi_{X,Y}$ is natural in $\omega$, and the right legs agree: the right leg of $K(X)\kcomp K(Y)$ sends $(\omega,\gamma,\gamma')$ to $j(\gamma,\gamma')=\gamma'=j(\omega,\gamma')$. \emph{Naturality.} $K(g)$ acts on dilations by $-\sq(\id_W\otimes g)$, which commutes with marginalising to $W$, and restriction along its second component is the action of $\Dil_Y$; hence $K(g)\kcomp K(h)$ and $K(g\otimes h)$ act on the fibre $\Dil_{X\otimes Y}(\omega)$ by the same map $-\sq(\id_W\otimes g\otimes h)$, with the same second component $\id_W\otimes g\otimes h$. \emph{Unit.} $\Dil_I(\omega)=\{\omega\}$ since $\del_I=\id_I$, and the right leg of $K(I)$ sends $(\omega,\omega)$ to $\omega=\varepsilon(\omega,\ast)$. \emph{Coherence.} Marginalising in three steps, either bracketing identifies the iterated fibres with $\Dil_{X\otimes Y\otimes Z}(\omega)$ by the last dilation, and the units are the fibres of identities, since $\C$ is strict. \emph{Monoid.} $(\Dil,j)$ is the sum of the $K(Y)$ over the objects of $\C$, and $\kcomp$ preserves these sums in each variable because the elements of a monoidal product are pairs. Hence $\eta$ and $\mu$ are cells, and the monoid laws are those of $\Phi$ and $\iota$ on summands, together with the associativity and unit of $\otimes$ on objects, which hold on the nose since $\C$ is strict.
\end{proof}

An element of $K(Y_1)\kcomp\cdots\kcomp K(Y_n)$ at $\omega$ is a dependent tuple of dilations, called a \emph{run}: a list $(\gamma_1,\dots,\gamma_n)$ with $\gamma_k\in \Dil_{Y_k}(\gamma_{k-1})$ and $\gamma_0=\omega$, whose $k$-th entry $\gamma_k$ lies in the factor $K(Y_k)$. With $Y_{\le k}:=Y_1\otimes\cdots\otimes Y_k$ ($Y_{\le0}:=I$), the $n$-fold comparison $\Phi\colon K(Y_1)\kcomp\cdots\kcomp K(Y_n)\Rightarrow K(Y_{\le n})$, composed from the binary ones in any bracketing, sends it to $\gamma_n\in \Dil_{Y_{\le n}}(\omega)$ (Figure~\ref{fig:run}). Sequential updating keeps the run; batch updating takes $\Phi$.

\begin{figure}[htb]\centering
\begin{minipage}[c]{0.3\textwidth}\centering$\sdRun$\end{minipage}\hspace{6mm}%
\begin{minipage}[c]{0.58\textwidth}\setlength{\captionindent}{0pt}\caption{In $\C$. A run $(\gamma_1,\gamma_2)$ of $K(X)\protect\kcomp K(Y)$ at $\omega$, with $\gamma_1=\omega\sq\fan{\id_W,d_1}$ (dashed) and $\gamma_2=\gamma_1\sq\fan{\id_{W\otimes X},d_2}$ by Proposition~\ref{prop:kernel}; $\Phi$ sends it to the whole diagram $\gamma_2$.}\label{fig:run}\end{minipage}
\end{figure}
\begin{proposition}[Runs are conditional composites]\label{prop:runs}
Let $\omega$ be a state on $W$, and for $1\le k\le n$ let $d_k\colon W\otimes Y_{\le k-1}\to Y_k$ be channels. Put $\gamma_0:=\omega$ and $\gamma_k:=\gamma_{k-1}\sq\fan{\id,d_k}$. Then $(\gamma_1,\dots,\gamma_n)$ is a run of $K(Y_1)\kcomp\cdots\kcomp K(Y_n)$ at $\omega$, every run is of this form with each $d_k$ unique up to $\sim_{\gamma_{k-1}}$, and $\Phi$ sends it to $\gamma_n=\omega\sq\fan{\id_W,d_1\wsemi\cdots\wsemi d_n}$, where $\wsemi$ is the dependent sum of channels of Section~\ref{sec:markov}, the conditional composition of \cite[Def.~2.3]{DLRS25}, in any bracketing \cite[Prop.~2.5]{DLRS25}.
\end{proposition}
\begin{proof}
Deleting $Y_k$ from $\gamma_{k-1}\sq\fan{\id,d_k}$ gives $\gamma_{k-1}$ by naturality of $\del$, so $\gamma_k\in \Dil_{Y_k}(\gamma_{k-1})$, and $\gamma_{k-1}$ is the state $j(\gamma_{k-2},\gamma_{k-1})$ (for $k\ge2$) at which the $k$-th family is read; conversely Proposition~\ref{prop:kernel} at $\gamma_{k-1}$ gives $d_k$. The comparison $\Phi$ sends a run to its last dilation (Table~\ref{tab:K}), and induction on $k$ with~\eqref{eq:dsum} gives $\gamma_n=\omega\sq\fan{\id_W,d_1\wsemi\cdots\wsemi d_n}$.
\end{proof}
With $m$ instead of $j$, the $k$-th dilation is read at the marginal on $Y_{k-1}$, so each $d_k$ with $k\ge2$ reads only $Y_{k-1}$, and the conditional products of consecutive dilations form a Markov chain.

\begin{proposition}[Dilations with channels of data]\label{prop:liftcat}
For a state $\omega$ on $W$, the category of elements $\B\odot\mathrm{Coupl}(\omega,-)$ has the dilations $(X,\gamma)$ as objects and, as morphisms $(X',\gamma')\to(X,\gamma)$, the channels $g\colon X\to X'$ with $\gamma\sq(\id_W\otimes g)=\gamma'$, and it is a functor $I/\C\to\sCat$ in $\omega$. With the right leg $j(u,g):=u\otimes g$, the unit $(I,\omega)$ and the dependent sum $((X,\gamma),(Y,\gamma'))\mapsto(X\otimes Y,\gamma')$ and $(g,k)\mapsto g\otimes k$, these categories form a strict contextad on $\B$ \cite[Def.~3.15]{CM24} with identities as $\varepsilon$ and $\delta$. On objects it is the monoid $((\Dil,j),\eta,\mu)$ of Theorem~\ref{thm:K}, and $j$ sends $g$ to $\id_W\otimes g$, the second component of $K(g)$.
\end{proposition}
\begin{proof}
A morphism of composable pairs is $(g,k)$ with $k$ above $j(g)$, that is $\gamma_2\sq(\id_W\otimes g\otimes k)=\gamma_2'$, so $g\otimes k$ is a morphism. The right leg of a dependent sum is its last dilation, as for $\Phi$ in Table~\ref{tab:K}, so $\varepsilon$ and $\delta$ are identities, and the laws hold on the nose since $\C$ is strict.
\end{proof}

\section{Swaps and sequential and batch updating}\label{sec:updating}

\begin{definition}[Swaps]\label{def:swap}
The \emph{swap} ${s\colon K(-)\kcomp K(=)\Rightarrow K(=)\kcomp K(-)}$ is the natural isomorphism of functors $\C\times\C\to\CB$ with components
\[
s_{X,Y}:=\Phi_{X,Y}\sq K(\sigma_{X,Y})\sq\Phi_{Y,X}^{-1}\colon K(X)\kcomp K(Y)\Rightarrow K(Y)\kcomp K(X).
\]
It is natural in $X$ and $Y$ because $\Phi$ and $\sigma$ are natural and $K$ is a functor, and it exchanges the adjacent factors $K(X)$ and $K(Y)$ of a run.
\end{definition}

\begin{proposition}[Swaps are inversions]\label{prop:swap}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{At any state.} At $\omega$ on $W$, the second entry of $s_{X,Y}(\gamma,\gamma')$ is $\gamma'\sq(\id_W\otimes\sigma_{X,Y})$, the dilation $\gamma'$ with $X$ and $Y$ exchanged, and the first is its marginal on $W\otimes Y$.
\item \emph{At the unit.} At the state $\id_I$, a pair is $(\pi,\pi\sq\fan{\id_X,f})$ for a state $\pi$ on $X$ and a channel $f\colon X\to Y$, unique up to $\sim_\pi$, and
\[
s_{X,Y}(\pi,\ \pi\sq\fan{\id_X,f})=\bigl(\pi\sq f,\ (\pi\sq f)\sq\fan{\id_Y,f^\dagger_\pi}\bigr).
\]
The swap exchanges a prior and its dilation along $f$ for the predictive and its dilation along the inversion $f^\dagger_\pi$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $\Phi_{X,Y}$ sends $(\gamma,\gamma')$ to $\gamma'$, $K(\sigma_{X,Y})$ sends $\gamma'$ to $\gamma'\sq(\id_W\otimes\sigma_{X,Y})$, and $\Phi_{Y,X}^{-1}$ splits off the marginal. (ii) At $\id_I$ the first entry is a state $\pi$ on $X$ and the second a coupling of $\pi$ with a state on $Y$, which by Proposition~\ref{prop:kernel}(i) is $\pi\sq\fan{\id_X,f}\in\mathrm{Coupl}(\pi,\pi\sq f)$. By (i) the swap keeps this coupling, read with $Y$ first, and splits off its marginal $\pi\sq f$. By Proposition~\ref{prop:kernel}(ii) the same coupling disintegrates along $Y$ by an inversion, $\pi\sq\fan{\id_X,f}\sq\sigma_{X,Y}=(\pi\sq f)\sq\fan{\id_Y,f^\dagger_\pi}$. Hence the swap exchanges the two disintegrations of one coupling.
\end{proof}

\begin{lemma}[Coherence of the swaps]\label{lem:coh}
For objects $X,Y_1,\dots,Y_n$, let $S_k:=\id\kcomp s_{X,Y_k}\kcomp\id$ exchange the factors $K(X)$ and $K(Y_k)$ in $K(Y_1)\kcomp\cdots\kcomp K(Y_{k-1})\kcomp K(X)\kcomp K(Y_k)\kcomp\cdots\kcomp K(Y_n)$. Then
\[
S_1\sq S_2\sq\cdots\sq S_n\sq\Phi=\Phi\sq K(\sigma_{X,Y_{\le n}})
\]
as cells $K(X)\kcomp K(Y_1)\kcomp\cdots\kcomp K(Y_n)\Rightarrow K(Y_{\le n}\otimes X)$, where $\Phi$ is the $(n+1)$-fold comparison.
\end{lemma}
\begin{proof}
By naturality of $\Phi$ (Theorem~\ref{thm:K}), $S_k\sq\Phi=\Phi\sq K(\id\otimes\sigma_{X,Y_k}\otimes\id)$, since $s_{X,Y_k}$ is $\Phi\sq K(\sigma_{X,Y_k})\sq\Phi^{-1}$ and $\Phi$ is coherent. Composing over $k$ and using functoriality of $K$ gives $\Phi\sq K$ applied to $(\sigma_{X,Y_1}\otimes\id)\sq\cdots\sq(\id\otimes\sigma_{X,Y_n})$, which is $\sigma_{X,Y_{\le n}}$ by the hexagon axiom of the symmetry.
\end{proof}

Updating reads Lemma~\ref{lem:coh} at the unit state (Figure~\ref{fig:coh}).

\begin{figure}[htb]\centering
\begin{tikzcd}[column sep=large,row sep=large]
\tower{Y_2\colon f\\ Y_1\colon f\\ X\colon\pi}\arrow[r,"S_1"]\arrow[d,"\Phi"'] & \tower{Y_2\colon f\\ X\colon f^\dagger_\pi\\ Y_1\colon\pi\sq f}\arrow[r,"S_2"] & \tower{X\colon p_2\\ Y_2\colon f^\dagger_\pi\sq f\\ Y_1\colon\pi\sq f}\arrow[d,"\Phi"]\\
\tower{X\otimes Y_1\otimes Y_2\colon\pi\sq\fan{\id_X,f,f}}\arrow[rr,"K(\sigma_{X,\,Y_1\otimes Y_2})"'] & & \tower{Y_1\otimes Y_2\otimes X\colon(\pi\sq\fan{f,f})\sq\fan{\id,\fan{f,f}^\dagger_\pi}}
\end{tikzcd}
\caption{In $\CB$ at the unit state $\id_I$, for $n=2$ and $f_1=f_2=f$. A run is drawn as a column of its entries, the first at the bottom, each labelled by its object and the channel that gives it from the entries below (Proposition~\ref{prop:kernel}); each $S_k$ is an inversion (Proposition~\ref{prop:swap}), $p_2$ is the second sequential update of Definition~\ref{def:obs}, and the square is Lemma~\ref{lem:coh}.}\label{fig:coh}
\end{figure}

Kamiya and Welliaveetil define sequential and batch updates at data \cite[Secs.~4.1--4.2]{KW21}; the following definition keeps the data as inputs.

\begin{definition}[Sequential and batch updates]\label{def:obs}
Let $\pi$ be a state on $X$ and $f_k\colon X\to Y_k$ channels for $1\le k\le n$, with $f_{\le k}:=\fan{f_1,\dots,f_k}\colon X\to Y_{\le k}$, $f_{\le 0}:=\del_X$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Batch update.} An inversion $f_{\le n}^\dagger$ of $f_{\le n}$ at $\pi$.
\item \emph{Sequential updates.} $\zeta_0:=\pi$ and $p_0:=\pi$, and for $k\ge1$ a conditional $p_k\colon Y_{\le k}\to X$ of $X$ given $Y_{\le k}$ for the state $\zeta_{k-1}\sq(\id_{Y_{\le k-1}}\otimes\fan{f_k,\id_X})$ on $Y_{\le k}\otimes X$, with $\zeta_k:=(\pi\sq f_{\le k})\sq\fan{\id_{Y_{\le k}},p_k}$.
\end{enumerate}
\end{definition}

The $k$-th step conditions the joint state $\zeta_{k-1}$ of the data so far and $X$, so the posterior joint state is the next state, as for $j$.

\begin{theorem}[Sequential and batch updating]\label{thm:seq}
In the setting of Definition~\ref{def:obs}:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Agreement.} $\zeta_k=\pi\sq\fan{f_{\le k},\id_X}$ for $0\le k\le n$, and $p_k$ is an inversion of $f_{\le k}$ at $\pi$, so $p_k\sim_{\pi\sq f_{\le k}}f_{\le k}^\dagger$ for $1\le k\le n$: the sequential update is a batch update.
\item \emph{From coherence.} The dilations $\gamma_k:=\pi\sq\fan{\id_X,f_{\le k}}$, $0\le k\le n$, form a run $(\gamma_0,\dots,\gamma_n)$ of $K(X)\kcomp K(Y_1)\kcomp\cdots\kcomp K(Y_n)$ at $\id_I$. The swaps $S_1\sq\cdots\sq S_k$ put $\zeta_k$ in the factor $K(X)$, and Lemma~\ref{lem:coh} puts $\pi\sq\fan{f_{\le k},\id_X}$ there; the two readings of this one dilation give (i): the swaps produce the sequential updates one factor at a time, and $K(\sigma_{X,Y_{\le n}})$ the batch update at once.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By induction on $k$. At $k=0$, $\zeta_0=\pi$. If $\zeta_{k-1}=\pi\sq\fan{f_{\le k-1},\id_X}$, then $\zeta_{k-1}\sq(\id\otimes\fan{f_k,\id_X})=\pi\sq\fan{f_{\le k},\id_X}$ by coassociativity of $\cop$, and its conditional $p_k$ gives $\pi\sq\fan{f_{\le k},\id_X}=(\pi\sq f_{\le k})\sq\fan{\id,p_k}=\zeta_k$. This equation is~\eqref{eq:relinv} for $p_k$ as an inversion of $f_{\le k}$ at $\pi$, and inversions agree $\sim_{\pi\sq f_{\le k}}$.

(ii) $\gamma_k$ has marginal $\gamma_{k-1}$, so $(\gamma_0,\dots,\gamma_n)$ with $\gamma_0=\pi$ is a run. By Proposition~\ref{prop:swap}(i), $S_1$ replaces the first two dilations by $\pi\sq f_1$ and $\pi\sq\fan{f_1,\id_X}$, which is $\zeta_1$, and by induction on $k$, using the marginals of the lower entries, $S_1\sq\cdots\sq S_k$ leaves the run $(\pi\sq f_{\le 1},\dots,\pi\sq f_{\le k},\zeta_k,\dots)$: each $S_k$ applies $\sigma_{X,Y_k}$ to the dilation over $\zeta_{k-1}$, whose conditional of $X$ is $p_k$. By Lemma~\ref{lem:coh} for the first $k+1$ factors, whiskered by the identity on the rest, the same dilation is $\gamma_k\sq\sigma_{X,Y_{\le k}}=\pi\sq\fan{f_{\le k},\id_X}$, which by Proposition~\ref{prop:swap}(ii) for $f_{\le k}$ is $(\pi\sq f_{\le k})\sq\fan{\id,f_{\le k}^\dagger}$. Hence the two readings of one dilation give $\zeta_k=\pi\sq\fan{f_{\le k},\id_X}$ and $p_k\sim_{\pi\sq f_{\le k}}f_{\le k}^\dagger$ by Proposition~\ref{prop:kernel}.
\end{proof}
\begin{example}[The coin]\label{ex:coin}
In $\FinStoch$, the Markov category of finite sets and stochastic matrices, let $X=\{\mathrm{fair},\mathrm{biased}\}$ with $\pi=(\tfrac12,\tfrac12)$, and let $f\colon X\to Y=\{\mathrm{head},\mathrm{tail}\}$ give head with probability $\tfrac12$ and $\tfrac34$. The first flip is predicted by $\pi\sq f=(\tfrac58,\tfrac38)$, and after head the posterior is $\pi_1:=\delta_{\mathrm{head}}\sq f^\dagger_\pi=(\tfrac25,\tfrac35)$. The second flip is predicted by $\pi_1\sq f$, which gives head the probability $\tfrac{13}{20}$, and after a second head the posterior is $\pi_2=(\tfrac4{13},\tfrac9{13})$. The batch update gives $(\delta_{\mathrm{head}}\otimes\delta_{\mathrm{head}})\sq\fan{f,f}^\dagger_\pi$, proportional to $(\tfrac12\cdot\tfrac14,\tfrac12\cdot\tfrac9{16})$, which is $(\tfrac4{13},\tfrac9{13})$ as well. Each head moves the prior towards the biased coin.
\end{example}

For $n=2$ and $f_1=f_2=f$, Theorem~\ref{thm:seq}(i) is $p_2\sim_{\pi\sq\fan{f,f}}\fan{f,f}^\dagger_\pi$, the inversion of $f$ at the first posterior agreeing with the batch inversion, known from Lemma~11.11 of Fritz \cite{Fri20}, and measure-theoretically for supervised models from Theorem~3.1 of L\^e \cite{Le25}; (ii) obtains it from the coherence of $K$. The observations may also depend on earlier data, $f_k\colon X\otimes Y_{\le k-1}\to Y_k$, with $f_{\le k}$ the iterated dependent sum $f_{\le k-1}\wsemi f_k$ in place of $\fan{f_1,\dots,f_k}$ and with $f_k$ reading the copy of $Y_{\le k-1}$ in Definition~\ref{def:obs}(ii); both (i) and (ii) hold with the same proofs.

\section{Applications}\label{sec:asr}

\subsection{Data and the Bayes filter}\label{sec:data}

\begin{proposition}[Updating at data]\label{prop:data}
In the setting of Definition~\ref{def:obs}, let $y_k$ be deterministic states on $Y_k$, $z_k:=y_1\otimes\cdots\otimes y_k$ and $z_0:=\id_I$, and suppose that the data determine the classes: $z_k\sq g=z_k\sq g'$ whenever $g\sim_{\pi\sq f_{\le k}}g'$, for $1\le k\le n$. Then for $1\le k\le n$, $(z_{k-1}\otimes\id_{Y_k})\sq p_k$ is an inversion of $f_k$ at $\pi_{k-1}:=z_{k-1}\sq p_{k-1}$, so the posteriors $\pi_k=z_k\sq p_k$ are obtained one datum at a time, and the last one, $\pi_n$, equals $z_n\sq g$ for every batch update $g$.
\end{proposition}
\begin{proof}
For $k=1$ the claim is the defining equation of $p_1$, since $z_0=\id_I$ and $p_0=\pi$. For $k\ge2$, by Theorem~\ref{thm:seq}(i) both sides of the defining equation of $p_k$ are states $(\pi\sq f_{\le k-1})\sq\fan{\id,h}$ and $(\pi\sq f_{\le k-1})\sq\fan{\id,h'}$ on $Y_{\le k-1}\otimes Y_k\otimes X$, where $h:=p_{k-1}\sq\fan{f_k,\id_X}$ and $h':=(p_{k-1}\sq f_k)\wsemi p_k$ by~\eqref{eq:dsum}. Hence $h\sim_{\pi\sq f_{\le k-1}}h'$ by Proposition~\ref{prop:kernel}, and the hypothesis at $z_{k-1}$ gives $z_{k-1}\sq h=z_{k-1}\sq h'$, which, since $z_{k-1}$ is deterministic, is~\eqref{eq:relinv} for $(z_{k-1}\otimes\id_{Y_k})\sq p_k$ as an inversion of $f_k$ at $\pi_{k-1}$. Finally $p_n\sim_{\pi\sq f_{\le n}}g$ by Theorem~\ref{thm:seq}(i), and the hypothesis at $z_n$ gives $z_n\sq g=z_n\sq p_n=\pi_n$. The hypothesis cannot be dropped: at a datum of predicted probability zero, a conditional may take any value.
\end{proof}

In Example~\ref{ex:coin} the hypothesis holds because the data have positive predicted probability $\tfrac58$ and $\tfrac{13}{20}$, and in $\FinStoch$ two channels that agree almost surely under a state agree at every point of positive probability under it.

\begin{remark}[Deferred evidence]\label{rem:pj}
In Theorem~\ref{thm:seq}(i) the data are open inputs of $p_k$ and $f_{\le n}^\dagger$. In $\FinStoch$ a state $\nu$ on $Y_{\le n}$ that weighs only data of positive predicted probability under $\pi\sq f_{\le n}$ thus gives $\nu\sq p_n=\nu\sq f_{\le n}^\dagger$. Plugging $\nu_1$ in early is another update, since an inversion is not affine in its prior \cite[Prop.~5.3(2)]{Jac19}: with $\pi=(\tfrac12,\tfrac12)$, $f(0)=(\tfrac45,\tfrac15)$, $f(1)=(\tfrac12,\tfrac12)$, $\nu_1=(\tfrac7{10},\tfrac3{10})$ and $\nu_2=(\tfrac35,\tfrac25)$, the first point of $X$ gets $0.49809$ from the batch update and $0.49827$ from early plugging.
\end{remark}

\begin{proposition}[The Bayes filter with feedback]\label{prop:filter}
Let $\pi$ be a state on $X_1$, and let $h_k\colon Y_{\le k-1}\otimes X_{k-1}\to X_k$ for $2\le k\le n$ and $e_k\colon Y_{\le k-1}\otimes X_k\to Y_k$ for $1\le k\le n$ be channels, the transitions and the emissions of a hidden Markov model with feedback \cite[Def.~4.1]{BK26}.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{A run.} The model is a run of $K(X_1)\kcomp K(Y_1)\kcomp\cdots\kcomp K(X_n)\kcomp K(Y_n)$ at $\id_I$ whose entry in $K(X_k)$ reads $Y_{\le k-1}$ and $X_{k-1}$ by $h_k$ and whose entry in $K(Y_k)$ reads $Y_{\le k-1}$ and $X_k$ by $e_k$.
\item \emph{The filter.} Put $X_0:=I$, $h_1:=\pi$ and $\zeta_0:=\id_I$. For $1\le k\le n$, let $p_k\colon Y_{\le k}\to X_k$ be a conditional of $X_k$ given $Y_{\le k}$ for the state $\zeta_{k-1}\sq\fan{\id\otimes\del_{X_{k-1}},h_k}\sq\fan{\id,e_k}$, and let $\zeta_k:=\nu_k\sq\fan{\id,p_k}$ for its marginal $\nu_k$ on $Y_{\le k}$. Then $\zeta_k$ is the marginal on $Y_{\le k}\otimes X_k$ of the last dilation of the run~(i). Hence $p_k$ is a conditional of $X_k$ given all data so far.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) is Proposition~\ref{prop:runs}, and it needs $j$, since with $m$ an entry reads only the entry before it. (ii) Since the model cut after $Y_k$ is a run of the first $2k$ factors, it suffices to treat $k=n$. For $k=1,\dots,n$, apply to the run, when $k\ge2$, $K(\del_{X_{k-1}})$ on the factor $K(X_{k-1})$ followed by $\iota^{-1}$ and the unitor, and then the swap $s_{X_k,Y_k}$ (Figure~\ref{fig:filter}). By induction, before the $k$-th swap the entries in $K(Y_1),\dots,K(Y_{k-1})$ are $\nu_1,\dots,\nu_{k-1}$, the entries in $K(X_k)$ and $K(Y_k)$ are $\zeta_{k-1}\sq\fan{\id\otimes\del_{X_{k-1}},h_k}$ and its dilation by $e_k$, and the entries above keep their channels. Indeed, deleting the factor $K(X_{k-1})$ restricts the entries above it along $\id\otimes\del_{X_{k-1}}$, which deletes $X_{k-1}$ from them, and only the entry by $h_k$ reads $X_{k-1}$. By Proposition~\ref{prop:swap}(i) the swap at $\nu_{k-1}$ replaces the two entries by the marginal $\nu_k$ and the same coupling with $Y_k$ before $X_k$, which is $\zeta_k$ by the choice of $p_k$. By naturality of $\Phi$ and its coherence with $\iota$, as in the proof of Lemma~\ref{lem:coh}, the composite of these cells followed by $\Phi$ is $\Phi$ followed by $K(c)$, where the channel $c$ deletes $X_1,\dots,X_{n-1}$ and moves $X_n$ to the end. Hence the last entry $\zeta_n$ is the image under $c$ of the last dilation of the model.
\end{proof}

\begin{figure}[htb]\centering
\begin{tikzcd}[column sep=1.6em,row sep=normal]
\tower{Y_2\colon e_2\\ X_2\colon h_2\\ Y_1\colon e_1\\ X_1\colon\pi}\arrow[r,"s_{X_1,Y_1}"]\arrow[d,"\Phi"'] & \tower{Y_2\colon e_2\\ X_2\colon h_2\\ X_1\colon p_1\\ Y_1\colon\pi\sq e_1}\arrow[r,"K(\del_{X_1})"] &[1.6em] \tower{Y_2\colon e_2\\ X_2\colon\fan{\id,p_1}\sq h_2\\ Y_1\colon\pi\sq e_1}\arrow[r,"s_{X_2,Y_2}"] &[0.7em] \tower{X_2\colon p_2\\ Y_2\colon\fan{\id,\fan{\id,p_1}\sq h_2}\sq e_2\\ Y_1\colon\pi\sq e_1}\arrow[d,"\Phi"]\\
\tower{X_1\otimes Y_1\otimes X_2\otimes Y_2\colon\\ \pi\wsemi e_1\wsemi h_2\wsemi e_2}\arrow[rrr,"K(c)"'] & & & \tower{Y_1\otimes Y_2\otimes X_2\colon\zeta_2}
\end{tikzcd}
\caption{In $\CB$ at the unit state $\id_I$, for $n=2$: Proposition~\ref{prop:filter}(ii). Runs are drawn as in Figure~\ref{fig:coh}, with symmetries and deletions of inputs implicit. The swaps update by $p_1$ and $p_2$, and $K(\del_{X_1})$, followed by $\iota^{-1}$ and the unitor, predicts by the predicted prior $\fan{\id,p_1}\sq h_2$. The channel $c$ deletes $X_1$ and moves $X_2$ to the end, and the square commutes by naturality of $\Phi$ and its coherence with $\iota$.}\label{fig:filter}
\end{figure}

Without feedback the recursion of Proposition~\ref{prop:filter}(ii) is \cite[Prop.~4.2]{FKMSW24}, in Markov categories with conditionals. With feedback it is Theorem~4.6 of Bannai and Kurisaki \cite{BK26} for a prior without parameter, which they prove in the stochastic category with a parametrised prior, standard Borel hidden states and countably generated observation spaces, where the conditionals exist \cite[Thm.~2.2(ii)]{BK26}. The proof above uses only the existence of the conditionals $p_k$ of states. Feedback costs nothing, because with $j$ each entry reads all entries below it. The Markov property enters only where deleting $K(X_{k-1})$ changes no channel above it. For $X_k=X$ and $h_k=\del_{Y_{\le k-1}}\otimes\id_X$, (ii) agrees with Definition~\ref{def:obs}(ii) for the observations $e_k$ reading earlier data, up to the order of the factors: $\nu_k\sq\fan{\id,p_k}$ and $\pi\sq f_{\le k}$ coincide by induction on $k$, as in the proof of Theorem~\ref{thm:seq}(i), and Theorem~\ref{thm:seq}(i) is its agreement with the batch update.

\begin{remark}[Unifilar machines]\label{rem:virgo}
Let $\C$ be strongly representable \cite[Def.~1.4]{Vir23}, with distribution objects $\mathrm{samp}_X\colon PX\to X$. Examples are $\mathsf{BorelStoch}$ and the Kleisli category of the distribution monad \cite[Sec.~1.1, App.~A.1]{Vir23}, but not $\FinStoch$, whose sets with two or more elements have a continuum of states and no distribution object. Let the observations of Definition~\ref{def:obs} be one channel $f_k=f\colon X\to Z$, and let $\mathrm{Bayes}_f\colon PX\otimes Z\to PX$ be the update of Virgo's unifilar machine of $f$, the Bayes filter of $f$ \cite[Def.~2.5, (23)]{Vir23}. Then
\[
p_k\sim_{\pi\sq f_{\le k}}(q\otimes\id_Z)\sq\mathrm{Bayes}_f\sq\mathrm{samp}_X
\]
for the deterministic $q\colon Z^{\otimes(k-1)}\to PX$ with $q\sq\mathrm{samp}_X=p_{k-1}$. Indeed $\mathrm{samp}_X\sq\fan{f,\id_X}=(\mathrm{samp}_X\sq f)\wsemi(\mathrm{Bayes}_f\sq\mathrm{samp}_X)$ \cite[(42)]{Vir23}, and precomposing $q$, which commutes with copying since it is deterministic, gives $p_{k-1}\sq\fan{f,\id_X}=(p_{k-1}\sq f)\wsemi((q\otimes\id_Z)\sq\mathrm{Bayes}_f\sq\mathrm{samp}_X)$. By~\eqref{eq:dsum} and Theorem~\ref{thm:seq}(i), the second channel of this dependent sum is then a conditional of the state that defines $p_k$, and conditionals agree almost surely. Thus each sequential update is, after sampling, one step of Virgo's Bayes filter from the previous one, and Virgo states without proof that the steps chain to the posterior \cite[App.~A.3]{Vir23}.
\end{remark}

\subsection{The reading in probability spaces}\label{sec:ps}

\begin{definition}[Probability spaces, \cite{Fri20}]\label{def:ps}
Let $\C$ be a Markov category with conditionals. Conditionals of states make $\C$ causal at states, which is all that $\PS_{\C}$ and the rules below use: the proof of \cite[Prop.~11.34]{Fri20} applies with domain $I$. Its probability spaces form the category $\PS_{\C}$, written $\mathsf{PS}(\C)$ in \cite{Fri20}, whose objects are the pairs $(X,\pi)$ of an object and a state on it, and whose morphisms $[h]_\pi\colon(X,\pi)\to(Y,\pi\sq h)$ are the classes of channels $h\colon X\to Y$ modulo $\sim_\pi$, with $[h]_\pi\sq[g']_{\pi\sq h}=[h\sq g']_\pi$ \cite[Lemma~13.4, Rem.~13.6, Prop.~13.9(a)]{Fri20}.
\end{definition}

The proofs below use three rules for a state $\pi$, Lemmas~13.4 and~13.5 and Remark~13.6 of Fritz \cite{Fri20}: (a) $g\sim_\pi g'$ implies $g\sq h\sim_\pi g'\sq h$, (b) $g\sim_{\pi\sq h}g'$ implies $h\sq g\sim_\pi h\sq g'$, and (c) $g\sim_\pi g'$ and $h\sim_\pi h'$ imply $\fan{g,h}\sim_\pi\fan{g',h'}$.

\begin{proposition}[The contextad of disintegrations]\label{prop:dis}
A \emph{disintegration} at $(W,\omega)$ in $\PS_{\C}$ is a morphism $[c]_\omega\colon(W,\omega)\to(X,\omega\sq c)$, and its base change along $[h]_{\omega'}\colon(W',\omega')\to(W,\omega)$ is the composite $[h\sq c]_{\omega'}$.
By Proposition~\ref{prop:kernel}, $[c]_\omega\mapsto\omega\sq\fan{\id_W,c}$ identifies the disintegrations at $(W,\omega)$ with values in $X$ with the dilations $\Dil_X(\omega)$. Put $(W,\omega)\odot[c]_\omega:=(W\otimes X,\omega\sq\fan{\id_W,c})$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Transport.} The relation
\[
\fan{\id_{W'},h\sq c}\sq\fan{\del_{W'}\otimes\id_X,e}\sim_{\omega'}h\sq\fan{\id_W,c}\sq\fan{\del_W\otimes\id_X,\id_{W\otimes X}}
\]
determines a unique morphism $[e]\colon(W',\omega')\odot[h\sq c]_{\omega'}\to(W,\omega)\odot[c]_\omega$.
\item \emph{Contextad.} The disintegrations form a split discrete fibration over $\PS_{\C}$, and with the action $\odot$, (i) on morphisms, the unit disintegrations $[\del_W]_\omega$ and the dependent sum $[c]_\omega\wsemi[d]_{\omega\sq\fan{\id_W,c}}:=[c\wsemi d]_\omega$, they form a strict contextad on $\PS_{\C}$ \cite{CM24}.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The right-hand side is a state on $W'\otimes X\otimes W\otimes X$ whose marginal on $W'\otimes X$ is $\omega'\sq\fan{\id_{W'},h\sq c}$, so Proposition~\ref{prop:kernel} for that marginal gives a unique class $[e]$, whose codomain is $\omega'\sq h\sq\fan{\id_W,c}=\omega\sq\fan{\id_W,c}$; it depends only on $[h]_{\omega'}$ and $[c]_\omega$ by (a)--(c). (ii) Since composition in $\PS_{\C}$ is well defined and associative, base change is a functor from $\PS_{\C}^{\op}$ to large sets, and the disintegrations are its category of elements. The transport of (i) is functorial because the transport along $h'\sq h$ satisfies the defining relation of the composite by (a) and (b). By~\eqref{eq:dsum}, $[c\wsemi d]_\omega$ depends only on the two classes, $(W,\omega)\odot([c]\wsemi[d])=((W,\omega)\odot[c])\odot[d]$, and $(h\sq c)\wsemi(e\sq d)\sim_{\omega'}h\sq(c\wsemi d)$ by (a) and (i), so the dependent sum preserves the chosen cartesian morphisms on the nose. Finally $\fan{\id_W,\del_W}=\id_W$, $\del_W\wsemi c=c=c\wsemi\del_{W\otimes X}$, and both bracketings of $c\wsemi d\wsemi d'$ copy $W$ and apply $c$, $d$ and $d'$ once. With discrete fibres the structure cells are identities and the axioms hold.
\end{proof}

Base change in this contextad is precomposition, not pullback, since the marginal projections of $\PS_{\C}$ need not have pullbacks. Inversion is a disintegration, and reversing a dependent sum inverts it.

\begin{proposition}[Reversed sums, \cite{CJ19,Fri20}]\label{prop:rev}
Let $\pi$ be a state on $X$, $f\colon X\to Y$ and $g\colon Y\to Z$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Inversion.} For $h\colon X\to W$, the inversions of $h$ at $\pi$ form the disintegration $[h]^\dagger_\pi$ at $(W,\pi\sq h)$ that Proposition~\ref{prop:kernel} sends to $\pi\sq\fan{h,\id_X}$. It depends only on $[h]_\pi$, $[\id_X]^\dagger_\pi=[\id_X]_\pi$, and $[h^\dagger_\pi]^\dagger_{\pi\sq h}=[h]_\pi$; with~(iii) the classes form an identity-on-objects functor $\dagger\colon\PS_{\C}^{\op}\to\PS_{\C}$.
\item \emph{Reversal.} The dependent sums $\pi\wsemi f\wsemi g$ and $(\pi\sq f\sq g)\wsemi g^\dagger_{\pi\sq f}\wsemi f^\dagger_\pi$, read with $g$ and $f^\dagger_\pi$ on the copy of $Y$, are $\pi\sq\fan{\id_X,f\sq\fan{\id_Y,g}}$ and $\pi\sq f\sq g\sq\fan{\id_Z,g^\dagger_{\pi\sq f}\sq\fan{\id_Y,f^\dagger_\pi}}$, and they agree up to the symmetry $X\otimes Y\otimes Z\cong Z\otimes Y\otimes X$.
\item \emph{Functoriality.} $[f\sq g]^\dagger_\pi=[g]^\dagger_{\pi\sq f}\sq[f]^\dagger_\pi$.
\end{enumerate}
\end{proposition}
This is the dagger of Cho and Jacobs and of Fritz \cite[Cor.~5.6]{CJ19}, \cite[Rem.~13.10]{Fri20}: (ii) reads the conditional product of couplings \cite[(12.3), Rem.~12.10]{Fri20} in both directions, and deleting $Y$ gives the chain rule~(iii) \cite[Thm.~5.2]{Smi20}, \cite[Thm.~4.3.14]{Smi22}.

\begin{proposition}[The dagger as a morphism of contextads]\label{prop:dagmor}
Let $F\colon\B\to\PS_{\C}$ send a state $\omega$ on $W$ to $(W,\omega)$ and the morphism $\omega'\to\omega$ given by $u\colon W\to W'$ to $[u]^\dagger_\omega\colon(W',\omega')\to(W,\omega)$. Then $F$ is a functor, and the bijections $\omega\sq\fan{\id_W,d}\mapsto[d]_\omega$ of Proposition~\ref{prop:kernel}(i) form a strict morphism of contextads \cite[Def.~4.25]{CM24} over $F$ from the dilations, with the right leg $j$, the unit $(I,\omega)$ and the dependent sum of Proposition~\ref{prop:liftcat} on objects, to the disintegrations of Proposition~\ref{prop:dis}. In particular the transport of Proposition~\ref{prop:dis}(i) along $F(u)$ at a dilation $\gamma$ is $[u\otimes\id_X]^\dagger_\gamma$.
\end{proposition}
\begin{proof}
$F$ is the quotient $u\mapsto[u]_\omega$ followed by the dagger of Proposition~\ref{prop:rev}(i). The equation of Bayes for $u$ gives $\omega'\sq\fan{\id_{W'},u^\dagger_\omega\sq d}=\gamma\sq(u\otimes\id_X)$ for $\gamma=\omega\sq\fan{\id_W,d}$, so the bijections commute with base change, and the joint state in (i) with $h=u^\dagger_\omega$ is $\gamma\sq\fan{u\otimes\id_X,\id}$, so the transport is an inversion of $u\otimes\id_X$ at $\gamma$, that is $F(j(u))$. The unit goes to $[\del_W]_\omega$ since $\del_W$ is the only channel into $I$, and the dependent sum to $[c\wsemi d]_\omega$ by~\eqref{eq:dsum}, so all comparisons are identities.
\end{proof}
\begin{proposition}[Generative and sequential sums]\label{prop:distel}
In the setting of Definition~\ref{def:obs}:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Generative.} The batch observation $f_{\le k}$ is the iterated dependent sum of $f_1,\dots,f_k$ over $(X,\pi)$, each reading $X$ alone.
\item \emph{Sequential.} $\pi\sq f_{\le k}=(p_0\sq f_1)\wsemi\cdots\wsemi(p_{k-1}\sq f_k)$, a dependent sum of the predictives, and $\zeta_k=\bigl((p_0\sq f_1)\wsemi\cdots\wsemi(p_{k-1}\sq f_k)\bigr)\wsemi p_k$. Hence $\pi\wsemi f_{\le k}$ and this sum agree up to the symmetry of $X\otimes Y_{\le k}$, and $[p_k]_{\pi\sq f_{\le k}}=[f_{\le k}]^\dagger_\pi$ in $\PS_{\C}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) By induction, $f_{\le k-1}\wsemi f_k=\fan{f_{\le k-1},f_k}=f_{\le k}$ when $f_k$ reads only $X$. (ii) By Theorem~\ref{thm:seq}(i), $\zeta_k=\pi\sq\fan{f_{\le k},\id_X}=(\pi\sq f_{\le k})\sq\fan{\id,p_k}$, and deleting $X$ from $\zeta_{k-1}\sq(\id\otimes\fan{f_k,\id_X})$ gives $\pi\sq f_{\le k}=(\pi\sq f_{\le k-1})\sq\fan{\id,p_{k-1}\sq f_k}$, which is $(\pi\sq f_{\le k-1})\wsemi(p_{k-1}\sq f_k)$. Induction and~\eqref{eq:dsum} give the sums, and Proposition~\ref{prop:rev}(i) the class.
\end{proof}

\begin{proposition}[Inversion with supports]\label{prop:support}
Let every state $\pi$ on $X$ have a chosen support, a pair $X_\pi\xrightarrow{i_\pi}X\xrightarrow{r_\pi}X_\pi$ with $i_\pi\sq r_\pi=\id$ such that $h\sim_\pi h'$ if and only if $i_\pi\sq h=i_\pi\sq h'$ \cite[Def.~13.20]{Fri20}, \cite[Def.~4]{BH22}. Then $\Supp(X,\pi):=X_\pi$ and $\Supp([h]_\pi):=i_\pi\sq h\sq r_{\pi\sq h}$ define a functor $\Supp\colon\PS_{\C}\to\C$, which sends the class $[f^\dagger_\pi]_{\pi\sq f}$ of an inversion to the inversion $i_{\pi\sq f}\sq f^\dagger_\pi\sq r_\pi$ with support of Braithwaite and Hedges \cite[Prop.~15]{BH22}. Hence every equation between classes in $\PS_{\C}$ holds strictly between supports.
\end{proposition}
\begin{proof}
$\Supp$ is well defined because $i_\pi\sq h$ depends only on $[h]_\pi$. For $h\colon X\to Y$, $g'\colon Y\to Z$ and $\nu:=\pi\sq h$, the support property turns $i_\nu\sq r_\nu\sq i_\nu=i_\nu$ into $[r_\nu\sq i_\nu]_\nu=[\id]_\nu$, hence $[h\sq r_\nu\sq i_\nu\sq g']_\pi=[h\sq g']_\pi$, and applying $i_\pi\sq-\sq r_{\nu\sq g'}$ gives $\Supp([h]_\pi)\sq\Supp([g']_\nu)=\Supp([h\sq g']_\pi)$, while identities go to $i_\pi\sq r_\pi=\id$. The value at $[f^\dagger_\pi]_{\pi\sq f}$ is the definition.
\end{proof}

\begin{remark}[Dependent Bayesian lenses]\label{rem:dbl}
Dependent Bayesian lenses let the backward object depend on the state and allow any backward morphism \cite[Sec.~4]{BH22}, \cite[Def.~15]{BHS23}, so they do not arise from contextful arrows on $\B$, which move the state instead. Their canonical inversion does: $f\mapsto(f,([f]^\dagger_\pi)_\pi)$ is a functor by Proposition~\ref{prop:rev}, into the category of \cite[Rem.~23]{BHS23} whose morphisms are pairs $(f,(f^\sharp_\pi)_\pi)$ of a channel and morphisms $f^\sharp_\pi\colon(Y,\pi\sq f)\to(X,\pi)$ of $\PS_{\C}$, and by Proposition~\ref{prop:dagmor} its backward parts are the dilations given by the second entries of the swaps of Proposition~\ref{prop:swap}(ii). With supports, $\Supp$ sends it to the canonical inversions of \cite[Prop.~15]{BH22} and \cite[Prop.~21]{BHS23}.
\end{remark}

\section*{Acknowledgements}
Part of this work was presented at Categories in Tokyo on 3 November 2026. The author thanks Masayuki Hiyama for discussions.
\section*{Appendix: Notation}\label{app:notation}

{\small
\setlength{\LTpre}{4pt}\setlength{\LTpost}{0pt}
\newcommand{\nhead}[1]{\multicolumn{3}{@{}l}{\emph{#1}}\\}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{32mm}>{\raggedright\arraybackslash}p{88mm}>{\raggedright\arraybackslash}p{21mm}@{}}
\caption{Notation used across sections or shared with the series.}\label{tab:notation}\\
\toprule
symbol & meaning & first use\\
\midrule
\endfirsthead
\toprule
symbol & meaning & first use\\
\midrule
\endhead
\bottomrule
\endlastfoot
\nhead{(i) Composition}
$f\sq g$ & $f$ then $g$, at every level & Sec.~\ref{sec:markov}\\
$\cop$, $\del$, $\fan{f_1,\dots,f_n}$ & copy, delete, and $\cop^{(n)}\sq(f_1\otimes\cdots\otimes f_n)$ & Def.~\ref{def:markov}\\
$c\wsemi d$, $F\wsemi G$ & dependent sum of channels, and of families & \eqref{eq:dsum}\\
$\kcomp$ & monoidal product, unit $(\one,\varepsilon)$ & Lem.~\ref{lem:monoidal}\\
\nhead{(ii) Categories}
$\C$ & Markov category (script: a category variable) & Def.~\ref{def:markov}\\
$\St$, $\B$ & the states $\C(I,-)$, a family on $\C^{\op}$, and the base & Def.~\ref{def:lifts}\\
$\coKl(\wsemi)(\D,\D')$ & contextful arrows $\D\lto\D'$ and their cells & Def.~\ref{def:ctx}\\
$\Set$, $\FinStoch$, $\PS_{\C}$ & large sets, stochastic matrices, probability spaces & Sec.~\ref{sec:ctx}\\
\nhead{(iii) Structures}
$\D\odot F$, $\int F$, $f^*G$ & elements of a family $F$ on $\D$, their projection to $\D$, base change & Sec.~\ref{sec:ctx}\\
$\pi$, $\omega$, $\gamma$ & prior on $X$, base state on $W$, dilation & Def.~\ref{def:relinv}\\
$\mathrm{Coupl}$, $\Dil_X$, $\Dil$ & couplings, dilations with environment $X$ and all dilations, functors on $I/\C$ & Def.~\ref{def:lifts}\\
$m$, $j$ & right legs $\B\odot \Dil_X\to\B$, marginal and joint & Def.~\ref{def:feet}\\
$K$ & monoidal functor, $K(X):=(\Dil_X,j)$ & Def.~\ref{def:K}\\
$(\gamma_1,\dots,\gamma_n)$ & run, an element of $K(Y_1)\kcomp\cdots\kcomp K(Y_n)$ & Sec.~\ref{sec:K}\\
\nhead{(iv) Structure maps}
$\sigma$ & symmetry, $\sigma_{X,Y}\colon X\otimes Y\to Y\otimes X$ & Def.~\ref{def:markov}\\
$\Phi$, $\iota$ & comparisons of $K$ for $\otimes$ and for $I$ & Thm.~\ref{thm:K}\\
$s_{X,Y}$, $S_k$ & swap $\Phi_{X,Y}\sq K(\sigma_{X,Y})\sq\Phi_{Y,X}^{-1}$, and $S_k:=\id\kcomp s_{X,Y_k}\kcomp\id$ & Def.~\ref{def:swap}\\
\nhead{(v) Indices and updating}
$f^\dagger_\pi$ & inversion of $f$ at $\pi$ & Def.~\ref{def:relinv}\\
$\sim_\pi$, $[h]_\pi$ & almost sure equality, its classes in $\PS_{\C}$ & Def.~\ref{def:as}\\
$Y_{\le k}$, $f_{\le k}$ & $Y_1\otimes\cdots\otimes Y_k$, batch observation $\fan{f_1,\dots,f_k}\colon X\to Y_{\le k}$ & Sec.~\ref{sec:K}\\
$p_k$, $\zeta_k$ & sequential update $Y_{\le k}\to X$, joint state on $Y_{\le k}\otimes X$ & Def.~\ref{def:obs}\\
\end{longtable}}

\end{document}